\documentclass[10pt,a4paper]{article}
\usepackage[margin=1.1cm,footskip=6mm]{geometry}
\usepackage{amsmath,amsthm,amsfonts,amssymb,amscd,cite,graphicx}
\usepackage{titlesec,booktabs}
\usepackage[labelfont=bf,hypcap=false]{caption}
\usepackage{tikz}
\usepackage[bookmarks=false,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Sharp vertex bounds for homogeneous mono-unstable pyramids},pdfauthor={Liuning Peng}}
\titleformat{\section}{\normalfont\fontsize{12}{15}\bfseries}{\thesection}{1em}{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\doub}[1]{2\lvert #1\rvert}
\newcommand{\deficit}{\mathcal E}
\newcommand{\secgap}{\par\smallskip\noindent}
\definecolor{ink}{RGB}{28,52,76}
\definecolor{teal}{RGB}{0,107,101}
\definecolor{clay}{RGB}{166,68,30}
\let\oldbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\oldbibliography{#1}\setlength{\itemsep}{-1pt}}
\begin{document}
\baselineskip=0.20in
\noindent\textsc{Preprint}\hfill 15 December 2026
\par\vspace{12pt}
\noindent{\large\bfseries Sharp vertex bounds for homogeneous mono-unstable pyramids}\par\medskip
\noindent Liuning Peng\quad\href{https://orcid.org/0009-0004-2819-1782}{\small ORCID 0009-0004-2819-1782}
\begin{abstract}
\noindent
A homogeneous convex pyramid needs at least fifteen vertices to have exactly one strictly unstable equilibrium. If the apex projects orthogonally into the closed base, it needs at least sixteen. Both bounds are sharp. The key result is that the orthogonal projection of the whole pyramid onto the base plane has at least fifteen extreme points. We transfer a centroid constraint to this polygon and cut its boundary into two chains. A finite collection of rational sums of squares bounds a first moment along both chains simultaneously. The inequalities cover continuous coordinates and allow zero directional derivatives at other vertices. Lean checks the bounds and both examples using the volume centroid and strict local maxima on the full boundary.
\\[2mm]
\end{abstract}
\baselineskip=0.20in
\section{The projected polygon}
Let $B$ be a convex polygon of positive area and $q$ a point outside its plane. Give $K=\conv(B\cup\{q\})$ uniform volume density. Write $G$ for its volume centroid. A point $x$ of $\partial K$ is \emph{unstable} if the distance to $G$ has a strict local maximum at $x$ relative to $\partial K$. We call $K$ \emph{mono-unstable} when there is exactly one such point. We allow degeneracies elsewhere and impose no restriction on stable faces. Write $v(S)=\#\ext(S)$, let $\pi$ be orthogonal projection onto the base plane, and put $p=\pi q$, $Q=\pi K$.

\begin{theorem}\label{main}
If $K$ is mono-unstable, then $v(Q)\ge15$. The minimum of $v(K)$ over all such pyramids is $15$. Under the additional constraint $p\in B$, including $p\in\partial B$, the minimum is $16$. Every $15$-vertex example has $p\notin B$ and $\ext Q=\ext B\cup\{p\}$.
\end{theorem}
Indeed, $v(K)=v(B)+1$ and $\ext Q\subseteq\ext B\cup\{p\}$. If $p\in B$, then $Q=B$. Thus only the projected bound and attainment require proof. Since a pyramid has as many facets as vertices, the same minima hold for its facets.

Reg\H{o}s~\cite{regos} gave a pyramid with a seventeen-sided base, Lin~\cite{lin} a sixteen-vertex example and Bereiter~\cite{bereiter} a fifteen-vertex one. Bereiter also excluded bases of at most ten sides~\cite{ten}. We use his fifteen-vertex coordinates directly. For the closed-base class we use the symmetric example of~\cite{mirror}. The lower bound for the closed-base class requires no symmetry. Research notes~\cite{grid,chord,lower} record stages of the argument. Here the numerical exclusion uses continuous polynomial inequalities in place of the earlier interval grid.

The general question for polyhedra was studied by Boz\'oki et al.~\cite{bozoki}. Fourteen-vertex examples outside the pyramid class are reported by Mattioni~\cite{mattioni} and Patel~\cite{patel}. Our argument depends on the homothetic horizontal sections of a pyramid and leaves the minimum over all convex polyhedra open.

\section{Radial support}
For any vertex $x$ and another vertex $y$ write $D_x(y)=(x-G)\cdot(y-x)$. Call $y$ a \emph{blocker} if $D_x(y)\ge0$. A boundary point is unstable precisely when it is a vertex with no blocker. To see this, a nonvertex lies inside a boundary segment on which squared distance is strictly convex. At a vertex the incident edge directions generate the tangent cone. Hence a blocker gives an incident edge with nonnegative derivative, along which the squared distance increases strictly, even at equality. Conversely, strict negativity on all generators gives a strictly negative upper bound on the linear term over the compact set of unit tangent directions. It dominates the quadratic term near $x$.

Choose the base plane as $z=0$, write $q=(p,h)$ with $h>0$, and denote area centroids by $c_S$. At height $th$ the section is $(1-t)B+tp$. Integrating its area and first moments, using $\int_0^1(1-t)^2\,dt=1/3$ and $\int_0^1t(1-t)^2\,dt=1/12$, gives
\begin{equation}\label{G}
  |K|=h|B|/3,\qquad G=(o,h/4),\qquad 4o=3c_B+p.
\end{equation}
In particular $o$ is interior to $Q$. The planar product for an apex blocked by a base vertex $b$ must satisfy $(p-o)\cdot(b-p)\ge3h^2/4$. The reverse test is $(b-o)\cdot(p-b)\ge h^2/4$. The apex estimate $h^2/4$ in~\cite{mirror} was a weaker necessary condition, sufficient for that argument. The distinction is recorded in~\cite{exact}. Here we retain both height terms.

The sign of these corrections is useful. A base vertex can lose a planar blocker when one tests the apex in space. In the other direction, a strict supporting vertex of the outline always gives a strict supporting vertex of the solid.

\newpage
\baselineskip=0.19in
\begin{lemma}\label{radial}
If $K$ is mono-unstable, $Q$ has exactly one vertex $r$ such that $(r-o)\cdot(y-r)<0$ at every other vertex $y$ of $Q$. It is the unique vertex farthest from $o$. Every other vertex has exactly one blocking neighbour.
\end{lemma}
\begin{proof}
A farthest vertex has strict support by the identity
$2(x-o)\cdot(y-x)=\norm{y-o}^2-\norm{x-o}^2-\norm{y-x}^2$.
Every vertex of $Q$ comes from a vertex of $K$. At a strictly supporting projected vertex, each lift to a vertex of $K$ has strict spatial support. Products within the base agree with the planar ones, and products between different levels acquire the negative height terms above. This also works if the apex and a base vertex project to the same point. Two different strict supports in $Q$ would therefore violate uniqueness in $K$. For any other vertex the tangent cone argument gives a blocking neighbour. Both neighbours cannot block, since their directions generate the inward direction $o-x$, whose product with $x-o$ is negative.
\end{proof}
The projection argument does not need to identify the spatial level of the root. The related farthest-base-vertex lemma appears in Humeniuk's archive~\cite[Section 4.1]{hum} and in Bereiter~\cite[Section 3]{poly}.

\section{Transferring the first moment}
We need to retain the information in~\eqref{G} when $p$ is outside $B$ and part of the base boundary disappears in projection. The following form of Bereiter's transfer argument~\cite{ten} avoids division by the area behind the tangent chord.
\begin{lemma}\label{transfer}
For every convex polygon $B$ of positive area and every point $p$ of its plane,
\[
 p+3(c_B-c_Q)\in Q,\qquad Q=\conv(B\cup\{p\}).
\]
\end{lemma}
\begin{proof}
If $p\in B$ the assertion is immediate. Otherwise choose the farthest contacts $A,C$ along the two extreme rays from $p$ meeting $B$. Use affine coordinates $p=(0,0)$, $A=(1,0)$, $C=(0,1)$. Area centroids commute with this change of coordinates. The base lies in the first quadrant and contains the chord $AC$. With $z=x+y-1$, put $R=B\cap\{z\ge0\}$ and $T=\conv\{p,A,C\}$. Then $Q=R\cup T$, with interiors disjoint. Indeed, any point on a segment from $p$ to $B$ with $z\ge0$ lies between its chord intersection and its endpoint in $B$. This description includes a tangent ray running along a base edge.

\begin{center}
\begin{tikzpicture}[scale=2.0, every node/.style={font=\small}]
\coordinate (P) at (0,0);\coordinate (A) at (1,0);\coordinate (C) at (0,1);
\fill[clay!12] (P)--(A)--(C)--cycle;
\fill[teal!16] (A)--(1.21,.34)--(.96,.98)--(.35,1.26)--(C)--cycle;
\draw[ink,thick] (P)--(A)--(1.21,.34)--(.96,.98)--(.35,1.26)--(C)--cycle;
\draw[clay,dashed,very thick] (C)--(.10,.56)--(.42,.22)--(A);
\draw[ink,densely dotted,thick] (C)--(A);
\node[below left] at (P) {$p$};\node[below] at (A) {$A$};
\node[left] at (C) {$C$};\node[teal] at (.79,.78) {$R$};
\node[clay] at (.24,.23) {$T$};
\begin{scope}[xshift=3.6cm]
\fill[clay!12] (0,0)--(1,0)--(0,1)--cycle;
\draw[ink,thick] (0,0)--(1,0)--(0,1)--cycle;
\draw[clay,dashed,very thick] (0,1)--(.25,.25)--(1,0);
\draw[teal,very thick] (0,1)--(1,0);
\node[below left] at (0,0) {$p$};\node[below] at (1,0) {$A$};
\node[left] at (0,1) {$C$};\node[above right,teal] at (.5,.5) {$R=AC$};
\node[below left,clay,inner sep=1pt] at (.25,.25) {$d$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{The visible chord and the region $R$. Dashed edges of the base disappear from the outline. At right $B=\conv\{A,C,d\}$ with $d=(1/4,1/4)$. The rear area vanishes although $B$ has positive area.}\label{zero}
\end{center}

Write $S=\doub B$ and $R_0=\doub R$, using areas in the new coordinates. Thus $0\le R_0\le S\le R_0+1$. First we show $(c_B)_x\ge(c_Q)_x$. Triangulate both polygons from $A$, allowing zero-area triangles. For either polygon $H$ the centroid formula gives
\[
 3(c_H)_x=1+\frac{\sum_{ij} d_{ij}(x_i+x_j)}{\doub H},
 \qquad d_{ij}=\det(v_i-A,v_j-A),
\]
where $v_iv_j$ ranges over counterclockwise boundary edges. The contribution on the common rear chain from $A$ to $C$ is unchanged. Closing through $p$ in $Q$ adds zero, whereas the remaining terms for $B$ are nonnegative. Since $S\le\doub Q$, the claim follows. Triangulating from $C$ proves the same inequality for the $y$ coordinate.

It remains to show $3(z(c_B)-z(c_Q))\le1$. Put $U=6\int_R z$ and $V=6\int_B z$. We have $V\le U$ and $0\le U\le R_0^2$. To prove the last bound, follow the rear chain from $A$ to $C$. At vertex $i$ let $a_i$ and $m_i$ be accumulated double area and six times the integral of $z$ in the fan from $A$. Write $z_i=z(v_i)$ and $d_i=d_{i,i+1}$. Then $a_{i+1}=a_i+d_i$ and $m_{i+1}=m_i+d_i(z_i+z_{i+1})$. The increment of $a_i^2+2a_i z_i-m_i$ is
\[
 (2a_i+d_i)(d_i+z_{i+1}-z_i)
   =(2a_i+d_i)\det(v_i-C,v_{i+1}-C)\ge0.
\]
The potential thus increases weakly from zero to $R_0^2-U$. The triangle $T$ contributes $-1$ to $6\int_Q z$. Consequently
\[
 3(z(c_B)-z(c_Q))=\frac{V}{S}-\frac{U-1}{R_0+1}\le1,
 \qquad (R_0+1)V\le(R_0+1)U\le R_0(U+R_0)\le S(U+R_0).
\]
The two coordinate differences, multiplied by three, therefore give a point of $T$. The proof includes $R_0=0$. Figure~\ref{zero} illustrates the correction in~\cite{chord} to the positive-area assertion in~\cite{grid}. Bereiter~\cite{ten} treated the zero-area case separately.
\end{proof}

\newpage
\baselineskip=0.20in
\section{Two chains and a support value}
Suppose $K$ is mono-unstable and translate $o$ to the origin. Lemma~\ref{transfer} and~\eqref{G} give $-3c_Q\in Q$. If $L$ is a linear functional and $X=\max_Q L$, triangulating $Q$ from any vertex $w$ gives $3L(c_Q)\le L(w)+2X$. Thus
\begin{equation}\label{support}
 0\le 3L(c_Q)+X\le L(w)+3X .
\end{equation}
Since this holds in every direction, $-w/3\in Q$ for every vertex $w$. We use this half-plane constraint where the two chains meet.

Rotate and rescale the polygon so that $r=(-1,0)$. All its vertices are in the closed unit disk. Write its counterclockwise boundary as $p_0=r,p_1,\ldots,p_{n-1},p_n=r$. Direct an arrow from every nonroot vertex to its blocking neighbour. Squared radius increases strictly on each arrow, by the squared-distance identity in Lemma~\ref{radial}. Thus the $n-1$ arrows use different edges and all paths end at the root. Removing the unique unused edge $p_kp_{k+1}$ splits the arrows into two chains. On one chain the index decreases and on the other it increases. A chain may be empty.

Suppose $n\le14$. If necessary, reflect the plane in the horizontal axis and reverse the order to put the shorter chain first, so $0\le k\le6$. Repeat the terminal root to get fourteen edges. For an edge $p_i=A=(a,b)$, $p_{i+1}=U=(u,v)$ write $D=av-bu$ and $P=au+bv$. Every edge satisfies
\begin{align}
 \norm A^2,\norm U^2&\le1,\qquad D\ge0,\qquad D+v-b\ge0,\label{common}\\
 P&\ge\norm U^2 \quad(i<k),\qquad P\ge\norm A^2 \quad(i>k),\label{arms}\\
 P&\le\min\{\norm A^2,\norm U^2\},\qquad 3D-v+b\ge0 \quad(i=k).\label{closing}
\end{align}
The determinants in~\eqref{common} test the origin and $r$ against each directed side. Equation~\eqref{arms} is the blocking condition. At the cut we keep the weak inequalities implied by the absence of an arrow and test $-r/3=(1/3,0)$ against that side. Repeated edges satisfy the conditions with equality wherever required.

Choose the following integer $z$ according to the cut and set $L(x,y)=x+zy/1000$.
\[
\begin{array}{c|rrrrrrr}
 k&0&1&2&3&4&5&6\\ \hline
 z&-1250&-990&-750&-590&-425&-250&-80
\end{array}
\]
Choose any index $j$ with $L(p_j)=X=\max_Q L$. By~\eqref{support} with $w=r$ and the unit disk bound, $1/3\le X\le2$. In particular $1\le j\le13$. Triangulation from the origin yields
\begin{equation}\label{charge}
 \sum_{i=0}^{13} c_i=\doub Q\,\bigl(3L(c_Q)+X\bigr)\ge0,
 \qquad c_i=D\bigl(L(A)+L(U)+X\bigr).
\end{equation}
The extra copies of $r$ make zero contribution.

\begin{lemma}[Polynomial certificate]\label{exclude}
For every cut, the conditions~\eqref{common}--\eqref{closing}, $p_0=p_{14}=(-1,0)$, $1/3\le X\le2$ and $X=L(p_j)$ for some $1\le j\le13$ imply $\sum_i c_i<0$.
\end{lemma}
\begin{proof}
Split the possible marked indices into $[1,k]$ and $[k+1,13]$. The first interval is empty at $k=0$. If $k=j=1$, then $u^2+v^2\le-u$ at the first step. This gives $X=u-99v/100\le(99/200)^2<1/3$ by completing the square. Twelve intervals remain.

Fix such an interval $[\ell,h]$. At each vertex use two polynomials $V_{i,s}$ of degree at most four in its coordinates and $X-1$. The state is $s_i=\mathbf{1}_{j\le i}$. Write $V_i=V_{i,s_i}(p_i,X-1)$. The rational data in~\cite{lower} certify
\begin{equation}\label{bell}
 V_0<-7/1000,\qquad V_{14}=0,\qquad
 c_i\le V_i-V_{i+1}+1/2000 .
\end{equation}
We check the following three transitions. The third column gives the condition used for the entire interval.
\[
\begin{array}{ccll}
\text{state change}&\text{actual condition}&\text{check whenever}&\text{support variable}\\ \hline
0\to0&i+1<j&i+1<h& X \text{ free}\\
0\to1&i+1=j&\ell\le i+1\le h& X=L(U)\\
1\to1&i+1>j&\ell\le i& X \text{ free}.
\end{array}
\]
For each fixed $j$, the second column selects one row on every edge. Its condition implies the one in the third column, including at the cut and at both endpoints. The potential at a shared vertex is therefore the same in successive comparisons. Each interval gives $14+2(h-\ell)$ checks. The two intervals at $k=0,1$ contribute $38+36$ checks. For each of $k=2,\ldots,6$ the pair contributes $50$, giving $324$ in all.

\newpage
\noindent\textit{Verification of the local inequalities.} Write $w=X-1$. The ordered list of nonnegative polynomials is
\[
 (g_t)_{t=1}^9=\bigl(D,D+v-b,f_1,f_2,f_3,1-\norm A^2,1-\norm U^2,X-1/3,2-X\bigr),
\]
where $(f_1,f_2,f_3)$ is $(P-\norm U^2,0,0)$ before the cut, $(P-\norm A^2,0,0)$ after it, and $(\norm U^2-P,\norm A^2-P,3D-v+b)$ at the cut. For each transition the data give quadratics $s_\alpha$ and affine functions $t_{\beta d}$ such that
\begin{equation}\label{sos}
 V_i-V_{i+1}-c_i=\sum_\alpha s_\alpha^2+
 \sum_{d=1}^9 g_d\sum_\beta t_{\beta d}^2+\deficit,\qquad
 \sum_\gamma |[\mathbf x^\gamma]\deficit|\le 1/2000 .
\end{equation}
Here $\mathbf x=(a,b,u,v,w)$. Substitute the fixed root at either endpoint. For the marked transition substitute $X=L(U)$ in the two potentials, the charge and the constraints. The square factors may retain $w$, evaluated at $X-1$. All five variables have absolute value at most one. Hence~\eqref{sos} gives the claimed one-step bound even when any of the constraints is tight.

For reproducibility, the data for an interval are in \texttt{Book}$k$\texttt{L.lean} or \texttt{Book}$k$\texttt{R.lean} in~\cite{lower}, with L for $j\le k$. Entry $2i+s$ of \texttt{V} lists the coefficients of $V_{i,s}$ times $10^{18}$. Use all length-four products with repetition of $(1,a,b,w)$, in lexicographic order of nondecreasing index tuples. Entry $3i+m$ of \texttt{G}, with $m=0,1,2$ in table order, gives rows for the free squares followed by the nine groups of weighted squares. Each row is scaled by $10^9$. Use the same product convention with $(1,a,b,u,v,w)$ and lengths two and one, respectively. Missing trailing entries are zero. Subtract the squares as in~\eqref{sos}, collect like terms, and compare the sum of absolute integer coefficients after multiplying by $3\cdot10^{30}$ with $15\cdot10^{26}$. All 324 comparisons pass. The largest such sum in a separate direct expansion was $494892171612397\cdot 10^{12}$, at $k=2$, L, $i=2$, $m=2$. The constant initial row and the zero final row meet~\eqref{bell} in each file.

The Lean proof checks the same coefficient bound by integer arithmetic. It substitutes powers of $2^{136}$ with exponents $1,17,70,95,100$ for the five variables. The $126$ monomials of degree at most four have distinct exponent sums between 0 and 400, checked by finite enumeration. An absolute coefficient bound propagated through sums and products is checked to be below $2^{135}$ before balanced digit extraction. Thus no carry can change a coefficient. The sum of absolute digits bounds the error on the whole domain. The formal proof checks both the encoding and every transition. A floating-point semidefinite relaxation was used only to find the integer rows.

Finally sum~\eqref{bell}. The intermediate potentials cancel and $\sum_i c_i<-7/1000+14/2000=0$.
\end{proof}

The contradiction with~\eqref{charge} proves $v(Q)\ge15$. The argument uses only true extreme points of $Q$. Redundant generators, collinear projected points, hidden vertices and ties for the support value do not affect it.

\section{Attainment}
We give the two witnesses in their original units. In both arrays read consecutive pairs from left to right by rows, starting with index zero. The apex follows the base vertices. For the first witness we keep Bereiter's original order~\cite{bereiter}.
\[
\begin{array}{rrrr}
 (2632,-1106)&(3210,267)&(3090,1710)&(2325,3093)\\
 (-7,4846)&(-2295,3208)&(-3060,2085)&(-3381,1003)\\
 (-3377,-13)&(-3106,-924)&(-2608,-1691)&(-1923,-2271)\\
 (-1099,-2617)&(-197,-2683)&&
\end{array}
\quad
\begin{aligned}
 q&=(458,-2566,20),\\
 G&=\left(\frac{12640371}{93562360},-\frac{7715059}{46781180},5\right).
\end{aligned}
\]
Here $p$ is outside the base and vertex $4$ is the unique unstable point. For the second example~\cite[Section 5]{mirror} use
\[
\begin{array}{rrrr}
 (-100000,0)&(-67307,46892)&(-43373,63277)&(-19470,69918)\\
 (3488,68738)&(24163,60460)&(40785,45565)&(50892,24778)
\end{array}
\quad
\begin{aligned}
 q&=\left(\frac{198054848822048}{3920330609},0,1000\right),\\
 G&=(0,0,250).
\end{aligned}
\]
Append the reflections of entries $7,6,\ldots,1$ in the horizontal axis. Vertex $0$ is the unique unstable point. The apex foot lies strictly between vertex $0$ and the midpoint of edge $7$--$8$, hence inside $B$.

\newpage
\noindent For a direct check, let $b_i$ be the displayed planar points in cyclic order and $d_i=\det(b_i,b_{i+1})$, with subscripts taken modulo the base size. Each directed base edge has all the other vertices strictly on the same side, left for the first example and right for the second. Evaluating $c_B=\sum_i d_i(b_i+b_{i+1})/(3\sum_i d_i)$ and then~\eqref{G} gives the stated centroids. For the proposed root $r$ set $M=\max_{y\ne r}D_r(y)$ over the other vertices. Set $m=\min_{x\ne r}\max_{y\sim x}D_x(y)$, with $y\sim x$ ranging over the two base neighbours and the apex at a base vertex, and over the whole base vertex set at the apex. Exact substitution gives
\[
\begin{array}{c@{\quad\quad}r@{\quad\quad}r@{\quad\quad}r}
 v(K)& |K| & M & m\\ \hline
 15&233905900&-185293073642989/23390590 &111878719/93562360\\
 16&15681322436000/3&-3269300000 &694842
\end{array}
\]
Both rows have $M<0<m$. These computations certify strict instability at precisely the claimed vertex and finish the proof of Theorem~\ref{main}. Bereiter's example predates the independently obtained coordinates in~\cite{other}.

\section{Formal verification and data}
The fixed revisions~\cite{lower,attain} contain the certificate data, proofs and a list of source dependencies with checksums. For the geometry, \texttt{Block.bounds} takes a finite noncollinear set $A\subset\R^3$ and a point $q$ outside its affine span. These conditions force the span to be a plane. It assumes exactly one strict local maximum on the frontier of $K=\conv(A\cup\{q\})$ for distance to $|K|^{-1}\int_K x\,dx$. The counts use the extreme sets of the convex hull and its projection. The proof constructs the cyclic outline from the unordered input. The centroid uses the Bochner integral for Lebesgue measure.

For attainment, \texttt{WitnessData.lean} orders Bereiter's array as $0,13,12,\ldots,1$ so that its root is now $10$. It scales all lengths of the second example by $3920330609$. The map to Euclidean space negates the second coordinate of both lists and apices. These similarities preserve the signs of all the tests. The formal proof derives positive volume, identifies the integral centroid and places it in the interior. It checks the strict maximum on the entire frontier. The two upper counts by generators, combined with the lower bounds, prove equality of the actual extreme sets with the displayed sets. The foot condition for the second example is verified by a convex combination and orthogonality to the base plane.

To reproduce the check, collect the named imports from the pinned revisions listed in~\cite{attain}. With Lean 4.33.1 and Mathlib available as specified there, run \texttt{sh verify.sh --local-only} on Linux. The final two statements can also be checked by importing \texttt{Minimum} and asking Lean to type-check
\begin{quote}\small\ttfamily
example : IsLeast (Attain.counts false) 15 := Attain.minimum\\
example : IsLeast (Attain.counts true) 16 := Attain.closedMinimum
\end{quote}
The flag activates the closed-base condition. Both theorems use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The proof needs neither a numerical grid nor a trusted optimisation routine.

\secgap\textbf{Use of AI.} Liuning Peng directed the project. OpenAI Codex developed the arguments, searched for certificates, wrote the Lean proofs, ran checks and drafted most of the text. No independent human verification is claimed.


\small
\begin{thebibliography}{99}
\bibitem{poly}
T. Bereiter, \href{https://github.com/taylorbereiter/sequence-proof-notes/blob/c7b155d522a1f4612433d65c6629a5cd57659f24/geometry/gomboc/pyramids.tex}{Static equilibria of homogeneous convex pyramids}, preprint, 30 November 2026, revision \texttt{c7b155d}.
\bibitem{bereiter}
T. Bereiter, \href{https://github.com/taylorbereiter/sequence-proof-notes/blob/2efa6e9bc525d61a9e5d3f6e9d720019c96755ce/geometry/gomboc/mono-unstable-lattice-pyramids.md}{A uniform pyramid with fifteen vertices and one unstable corner}, research note, 2026, revision \texttt{2efa6e9}, \href{https://api.github.com/repos/taylorbereiter/sequence-proof-notes/releases/assets/818311109}{archived release metadata}.
\bibitem{ten}
T. Bereiter, \href{https://github.com/taylorbereiter/sequence-proof-notes/blob/5c58962fd707c2cfffa6219b2ec49ccc52b43477/geometry/gomboc/pyramids-through-ten-sides.md}{A uniform pyramid with one unstable vertex needs at least eleven base corners}, research note, 2026, revision \texttt{5c58962}.
\bibitem{bozoki}
S. Boz\'oki, G. Domokos, D. Papp, K. Reg\H{o}s, The smallest mono-unstable, homogeneous convex polyhedron has at least 7 vertices, \href{https://arxiv.org/abs/2401.17906}{arXiv:2401.17906}, 2024.
\bibitem{hum}
O. Humeniuk research archive, \href{https://github.com/ohresearchresults/gomboc-research/blob/0ec0d2569bd2b13c57b3bc6c7cad89882f7301b1/reports/minimum/minimum-0022.md}{Minimum-0022}, historical AI research report, 8 September 2026, Section 4.1.
\bibitem{lin}
S. H. Lin, Smallest known mono-unstable homogeneous convex polyhedron: $F=V=16$ (previous record 18), Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.21340690}{doi:10.5281/zenodo.21340690}.
\bibitem{mirror}
Magicalliuning, \href{https://gist.github.com/Magicalliuning/863063bfcbb3d2cde8f7182487555f24/146da8483aaa41db8e70dab8630f2c7131f3f00a}{The minimum for homogeneous pyramids with a mirror plane is 16 vertices}, research note and exact programs, 2026, revision \texttt{146da84}.
\bibitem{exact}
Magicalliuning, \href{https://gist.github.com/Magicalliuning/6f534aaceef49bd3e7b59d12b9587b19/923e5a055de90bbd241ec6cb8120f1adb4a5d6cc}{Lean supplement to the mirror-symmetric pyramid bound}, 2026, revision \texttt{923e5a0}.
\bibitem{other}
Magicalliuning, \href{https://gist.github.com/Magicalliuning/3fde07fbfd9d463ea5647305dd7310b8/d90eee059a7e609d69f9b8677db4ab64b94f8498}{Independent fifteen-vertex coordinates and exact verification}, research data, 2026, revision \texttt{d90eee0}.
\bibitem{grid}
Magicalliuning, \href{https://gist.github.com/Magicalliuning/2b8a026ff6c0e6e582e555130184467a/682d045566fdfc407ea35bb257e299441c56c8a7}{Fifteen vertices are necessary and sufficient for a homogeneous mono-unstable pyramid}, 2026, revision \texttt{682d045}, with the correction in~\cite{chord}.
\bibitem{chord}
Magicalliuning, \href{https://gist.github.com/Magicalliuning/76a64bc40bfe165a9d33703e3a545e35/caf901dc5a8dd472d2e71ee814b8a256ead0c10b}{Overhanging pyramids. A zero-area correction and a Lean proof from integrated sections}, 2026, revision \texttt{caf901d}.
\bibitem{lower}
Magicalliuning, \href{https://gist.github.com/Magicalliuning/6eaa0ecd50c52bb5e6e3225e76757d6c/b7af7cd105216785ac1d74ac890abcb87f8d57e8}{An unconditional Lean lower bound for mono-unstable homogeneous pyramids}, 2026, revision \texttt{b7af7cd}.
\bibitem{attain}
Magicalliuning, \href{https://gist.github.com/Magicalliuning/c7aa14e0563eed9593f34a648a6007c2/8ff3b10ad63b60f4219593a58bb89dea573886cf}{Exact vertex minima of homogeneous mono-unstable pyramids in Lean}, 2026, revision \texttt{8ff3b10}.
\bibitem{mattioni}
C. Mattioni, A homogeneous mono-unstable polyhedron with fourteen vertices, Zenodo, v1.0, 2026, \href{https://doi.org/10.5281/zenodo.24286668}{doi:10.5281/zenodo.24286668}.
\bibitem{patel}
R. Patel, A homogeneous mono-unstable convex polyhedron with 14 vertices, Zenodo, v1.0.0, 2026, \href{https://doi.org/10.5281/zenodo.25026527}{doi:10.5281/zenodo.25026527}.
\bibitem{regos}
K. Reg\H{o}s, Homogeneous, monostatic lattice polyhedra, or the magic pyramid with 17 sides, \emph{\'Ep\'it\'es -- \'Ep\'it\'eszettudom\'any} \textbf{53} (2025) 203--217, \href{https://doi.org/10.1556/096.2025.00142}{doi:10.1556/096.2025.00142}.
\end{thebibliography}
\end{document}